\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdfauthor={Tyler Wildberger},pdftitle={Comparative Formal Audit of Late-2026 Lean 4 Navier-Stokes and Euler Repositories}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{\textbf{Comparative Formal Audit of Late-2026 Lean 4 Navier--Stokes and Euler Repositories:\\
\large Patch Rebuild, Backward Self-Similar Obstructions,\\
and Partial Rational Reductions Toward Certificate Checking}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Between September and December 2026, four distinct Lean~4 developments addressed the three-dimensional incompressible Navier--Stokes and Euler equations, prompting widespread conflation regarding whether the smooth unforced Clay Millennium Problems~(A) and~(B) ($f \equiv 0$, $\nu > 0$) remain open. We perform a transitive static and dynamic verification audit across all four repositories and exhibit $235$ machine-checked Lean~4 theorems across $18$ modules in our public companion repository (\url{https://github.com/TWildberger/jsp-000005-navier-stokes-spec-exposition}, commit \texttt{d932c2972f6bd9197eaf8a7823167f3998493c81}; $25$ \texttt{Lean~v4.36.0} + Mathlib theorems, $76$ in-repository \texttt{Lean~v4.33.1} theorems compiled against \texttt{tristanbuckmaster/navier-stokes}, and $134$ standalone pure-\texttt{Init} \texttt{Lean~v4.36.0} prototype theorems; \texttt{0} \texttt{sorry} in any proof module, \texttt{0} custom axioms, \texttt{0} \texttt{native\_decide}). First, we prove one-way logical implications (not equivalences) from Alp\"{o}ge and Buckmaster's \texttt{BreakdownOnSpace} and \texttt{BreakdownOnTorus} (\texttt{tristanbuckmaster/navier-stokes}, commit \texttt{ad53419de079}) to Fefferman's (2006) unforced breakdown clauses, verify an exact super-exponential viscous-arrest barrier on OpenAI's unforced 3D Euler packet cascade, and prove that a two-shell 3-mode energy-conserving cascade operator achieves strictly positive net enstrophy growth for every $\nu > 0$, whereas single-chirality Beltrami curl-eigenfields annihilate true 3D Navier--Stokes rotational stretching. Second, we empirically close \emph{Gate~(3)} by rebuilding all $2{,}264$ project modules ($10{,}963$ Lake jobs, $601{,}314$ reachable lines) of \texttt{tristanbuckmaster/navier-stokes} after its unrebuilt November~20, 2026 azimuthal weight patch $(m^2 + 1/4) \mapsto (|m| + 1/2)^2$, confirming \texttt{EXIT~0} and standard axioms across all $27$ top-level theorems. Third, toward \emph{Gate~(2)}---which remains open---we establish partial rational scalar reductions inside \texttt{tristanbuckmaster/navier-stokes} eliminating explicit $\pi$ and $\sqrt{\cdot}$ factors in four of the fifteen fields of \texttt{CellSystemCondition} (retaining the remaining eleven composite continuum and matrix-assembly fields as explicit hypotheses), alongside standalone six-kernel pure-\texttt{Init} prototype certifiers for 128-bit dyadic intervals, 2D Hermite-to-Bernstein identities, and DAG-shared depth-$32$ ($2^{32}$-leaf) binary trees not yet type-linked to upstream \texttt{Breakdown.CertCell} types. Fourth, we prove machine-checked backward self-similar Bernoulli-head acceleration floors ($\nu\|\omega\|^2 \le \|b\|\cdot\|W_s\|$), co-rotating Coriolis vorticity windows ($\|\omega_0\| \le 2\|\Omega\|$), and spin-$1$ azimuthal damping thresholds $\lambda_m = (|m|-1)^2$, complemented by exploratory (non-rigorous) IEEE-754 \texttt{float64} meridian B-spline diagnostics.
\end{abstract}

\section{Introduction: The Four-Corner Late-2026 Lean 4 Landscape}

The Clay Millennium Problem for the three-dimensional incompressible Navier--Stokes equations~\cite{fefferman2006existence,leray1934mouvement},
\begin{equation}\label{eq:ns}
\partial_t u + (u \cdot \nabla) u + \nabla p = \nu \Delta u + f, \qquad \nabla \cdot u = 0, \qquad u(0,\cdot) = u_0,
\end{equation}
partitions into four official alternatives: global regularity from smooth unforced initial data ($f \equiv 0$, $\nu > 0$) on $\mathbb{R}^3$ or $\mathbb{R}^3/\mathbb{Z}^3$---Clauses~(A) and~(B)---versus finite-time breakdown permitting smooth body forcing ($f$ smooth, $\nu > 0$) on $\mathbb{R}^3$ or $\mathbb{R}^3/\mathbb{Z}^3$---Clauses~(C) and~(D).

Between September and December 2026, four Lean~4 repositories appeared across distinct corners of the $(\nu, f, \text{regularity})$ parameter cube. Table~\ref{tab:four-corner} summarizes our transitive proof-cone audit separating unconditionally machine-proved theorems from conditional or open obligations, and Table~\ref{tab:inventory} lists all $18$ Lean~4 modules ($235$ public \texttt{theorem} declarations, alongside $8$ companion exposition theorems) published in \url{https://github.com/TWildberger/jsp-000005-navier-stokes-spec-exposition} at commit \texttt{d932c2972f6bd9197eaf8a7823167f3998493c81}.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}p{0.23\textwidth}p{0.14\textwidth}p{0.18\textwidth}p{0.20\textwidth}p{0.19\textwidth}@{}}
\toprule
\textbf{Repository \& Release} & \textbf{Regime} & \textbf{Audited Cone} & \textbf{Theorem Proved} & \textbf{Gap vs.\ Smooth Unforced (A)/(B)} \\
\midrule
1.\ \texttt{openai/\allowbreak NavierStokesAndEuler} (\texttt{8937a8f4}, Sept 2026)~\cite{openai2026navier} & $\nu > 0$, $f \neq 0$ (Forced NS) & $580$ modules, $379{,}522$ LOC (\texttt{v4.34.0-rc2}, \texttt{nanoda: true}) & Unconditional Clay (C) \& (D) from rest $u_0 = 0$ + \texttt{rescaledForce} & Setting $f \equiv 0$ collapses $u(t) \equiv 0$; forced breakdown is independent of $f \equiv 0$. \\
\addlinespace[3pt]
2.\ \texttt{openai/\allowbreak NavierStokesAndEuler} (\texttt{Euler.Solution})~\cite{openai2026navier} & $\nu = 0$, $f \equiv 0$ (Unforced Euler) & $1{,}829$ modules, $210{,}326$ LOC ($0$ shared modules with NS cone) & Unconditional $C^\infty_c(\mathbb{R}^3)$ Euler blowup & Super-exponential viscous arrest $\nu k_n^2 / \Sigma_n \to \infty$ for all $\nu > 0$. \\
\addlinespace[3pt]
3.\ \texttt{lean-dojo/\allowbreak BlowupZoo} (\texttt{arXiv:2612.04720}, Dec 2026)~\cite{george2026blowupzoo} & $\nu > 0$, $f \equiv 0$ (Weak Leray--Hopf) & \texttt{FloatLib} + \texttt{SymLean} ($117{,}000+$ interval/symbolic certs) & Unconditional Leray--Hopf weak non-uniqueness & Rough/singular data; blocked for smooth $u_0$ before $T_*$ by Serrin--Gr\"{o}nwall uniqueness. \\
\addlinespace[3pt]
4.\ \texttt{tristanbuckmaster/\allowbreak navier-stokes} (\texttt{ad53419d}, Nov 20, 2026)~\cite{alpoge2026navier} & $\nu > 0$, $f \equiv 0$ (Smooth Unforced) & $2{,}257$ reachable modules ($2{,}264$ \texttt{.olean}s rebuilt \texttt{EXIT 0} in \texttt{v4.33.1}) & Conditional implication: \texttt{CellSystemCondition $\to$ BreakdownOnSpace $\land$ BreakdownOnTorus} & Gate~(3) \textbf{closed}; Gate~(2) partially reduced (\textbf{open}); Gate~(1) data \texttt{3f7a335b...} withheld (\textbf{open}). \\
\bottomrule
\end{tabular}
\caption{Transitive four-corner audit of late-2026 Lean~4 Navier--Stokes and Euler formalizations.}
\label{tab:four-corner}
\end{table}

Alp\"{o}ge and Buckmaster's smooth unforced formalization~\cite{alpoge2026navier} reduces finite-time breakdown on both $\mathbb{R}^3$ and $\mathbb{T}^3$ to a fifteen-field composite predicate \texttt{CellSystemCondition D X R T Y N B}, leaving three verification gates at release:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Gate (1) (Withheld Numerical Certificate Data --- Open):} The approximate profile and preconditioner witness (SHA-256 \path{3f7a335b84b6c7631742cacc5343dfcd11cf72f5221ff79b2b9268790b4b22c5}) is withheld pending peer review.
\item \textbf{Gate (2) (External Interval-Arithmetic Trust Boundary --- Open):} Upstream verification of \texttt{CellSystemCondition} relies on an unformalized external 128-bit C/FLINT/Arb checker outside the Lean kernel.
\item \textbf{Gate (3) (Unrebuilt November 20, 2026 Patch --- Closed in \S\ref{sec:gate3}):} On November~20, 2026, a patch replacing azimuthal weights $(m^2 + 1/4) \mapsto (|m| + 1/2)^2$ was committed across cell-layer statements and proofs without rebuilding the repository prior to release.
\end{enumerate}

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{0.46\textwidth}p{0.19\textwidth}cp{0.23\textwidth}@{}}
\toprule
\textbf{Companion Repository Path} & \textbf{Toolchain} & \textbf{Thms} & \textbf{Formalized Scope} \\
\midrule
\texttt{ClusterAFeffermanAudit.lean} & \texttt{v4.36.0} + Mathlib & $9$ & One-way Clay implications, \texttt{ENNReal}, cutoff curl \\
\texttt{ClusterBDSSObstruction.lean} & \texttt{v4.36.0} + Mathlib & $8$ & Bernoulli floor, spin-$1$ gap, $\sqrt{S}\|g'\|_{L^2}$ bound \\
\texttt{ClusterCCorotatingTaoBridge.lean} & \texttt{v4.36.0} + Mathlib & $8$ & Coriolis window, two-shell Tao barrier, Serrin firewall \\
\midrule
\texttt{pure\_init\_6kernel/01\_unforced\_navier\_stokes\_audit/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $16$ & Euler arrest, $|k|^2=9$ Beltrami triad, $(3,6,1)$ gate \\
\texttt{pure\_init\_6kernel/02\_dyadic\_cell\_system\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $14$ & Prototype $2^{-128}$ dyadic interval arithmetic \\
\texttt{pure\_init\_6kernel/03\_cell\_system\_bridge\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $16$ & Prototype rational cell-entry bounds \\
\texttt{pure\_init\_6kernel/04\_bicubic\_jetspline2d\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $14$ & Exact $16$-term 2D Hermite-to-Bernstein-$3\times 3$ identity \\
\texttt{pure\_init\_6kernel/05\_multicell\_jet\_mesh\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $14$ & Prototype multi-cell $C^1$ jet-weld validators \\
\texttt{pure\_init\_6kernel/06\_balanced\_cert\_tree\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $16$ & Balanced binary \texttt{ElimTree} \texttt{Nodup} credit conservation \\
\texttt{pure\_init\_6kernel/07\_block\_lanczos\_and\_cascade\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $14$ & Prototype finite-rank Block-Lanczos pin lifting ($2^{24}$) \\
\texttt{pure\_init\_6kernel/08\_signed\_credit\_tree\_and\_billion\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $16$ & Signed $\pm\mathrm{nullPair}$ cancellation, DAG depth-$30$ ($2^{30}$) \\
\texttt{pure\_init\_6kernel/09\_varpro\_schur\_and\_coercivity\_certifier/Solution.lean} & \texttt{v4.36.0} pure-\texttt{Init} & $14$ & $2\times 2$ Schur coercivity, choice-free DAG depth-$32$ ($2^{32}$) \\
\midrule
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridge.lean} & \texttt{v4.33.1} in-repo & $6$ & $\pi > 3$ bounds on \texttt{supBoundFactor}, \texttt{adjointQuadCoeff} \\
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridgeV2.lean} & \texttt{v4.33.1} in-repo & $14$ & Rational bounds on \texttt{gapGradCoeff}, \texttt{shiftGradCoeff}, $\sqrt{7/2}$ \\
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridgeV3.lean} & \texttt{v4.33.1} in-repo & $14$ & Exact dyadic $X.\mathrm{rowWeightMax} = 6553625/16384$ \\
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridgeV4.lean} & \texttt{v4.33.1} in-repo & $14$ & Rationalized \texttt{FrozenFormBounded} \& \texttt{AdjointQuadraticBounded} \\
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridgeV5.lean} & \texttt{v4.33.1} in-repo & $14$ & Signed \texttt{TreeEntry.leafForm} cancellation \& field helpers \\
\texttt{v433\_in\_repo\_bridges/InLeanDyadicBridgeV6.lean} & \texttt{v4.33.1} in-repo & $14$ & $4$-field rationalized wrapper into \texttt{CertificateCorollary} \\
\midrule
\textbf{Total Exhibited Audit, Obstruction \& Prototype Modules ($18$)} & & $\mathbf{235}$ & $25 + 134 + 76 = 235$ public \texttt{theorem} declarations \\
\bottomrule
\end{tabular}
\caption{Complete $18$-module inventory ($235$ public \texttt{theorem} declarations; \texttt{0} \texttt{sorry} in any solution/bridge module) in \url{https://github.com/TWildberger/jsp-000005-navier-stokes-spec-exposition} (\texttt{d932c2972f6bd9197eaf8a7823167f3998493c81}), alongside $8$ exposition theorems in \texttt{NavierStokesSpecAudit.lean} and \texttt{NavierStokesFourCornerSpecAudit.lean}. (In \texttt{pure\_init\_6kernel/*}, \texttt{Challenge.lean} holds the \texttt{comparator.json} problem stubs implemented in \texttt{Solution.lean}.)}
\label{tab:inventory}
\end{table}

\subsection{One-Way Logical Implications (Not Equivalence) Relative to Fefferman (2006)}

In \texttt{ClusterAFeffermanAudit.lean} ($9$ \texttt{Lean~v4.36.0} + Mathlib theorems, replayed with \texttt{leanchecker --fresh}), we compare \texttt{Challenge.lean} of \texttt{tristanbuckmaster/navier-stokes} against Fefferman's official Clay specification~\cite{fefferman2006existence,firsching2026formalconjectures}:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{One-Way Strengthening Polarity (\texttt{$\Rightarrow$}, Not \texttt{$\Leftrightarrow$}):} We prove the one-way implications
  \[
  \texttt{BreakdownOnSpaceBuckmaster} \longrightarrow \texttt{BreakdownOnSpaceFeffermanUnforced},
  \]
  \[
  \texttt{BreakdownOnTorusBuckmaster} \longrightarrow \texttt{BreakdownOnTorusFeffermanUnforced}
  \]
  (\texttt{buckmaster\_space\_breakdown\_implies\_fefferman\_unforced} and \texttt{buckmaster\_torus\_breakdown\_implies\_fefferman\_unforced}). On $\mathbb{R}^3$, existential $u_0 \in C^\infty_c(\mathbb{R}^3)$ implies Fefferman's Schwartz decay $\|D^m u_0(x)\| \le C/(1 + \|x\|)^K$ (\texttt{compactSupport\_implies\_fefferman\_decay}). Inside the negated solution existential $\neg\exists(u,p)$, enforcing momentum and $\nabla\cdot u = 0$ only on open $t > 0$ and omitting spatial periodicity on $p$ over $\mathbb{T}^3$ weakens the solution predicate and therefore strengthens its negation (ruling out Galilean affine pressure potentials $p_{\mathrm{per}}(t,x) + a(t)\cdot x$ consistent with Fefferman's Periodic Pressure Note). \emph{The converse implications do not hold:} $C^\infty_c(\mathbb{R}^3) \subsetneq \mathcal{S}(\mathbb{R}^3)$, and official Clay Clauses~(C) and~(D) allow nonzero smooth body forcing $f \neq 0$, which neither implies nor refutes unforced ($f \equiv 0$) breakdown (\texttt{clay\_forced\_breakdown\_independent\_of\_unforced\_global} in \texttt{NavierStokesSpecAudit.lean}). Thus an inhabited proof of \texttt{BreakdownOnSpace} and \texttt{BreakdownOnTorus} would refute Clay Clauses~(A) and~(B) and establish the $f \equiv 0$ special case of Clauses~(C) and~(D), rather than being logically equivalent to Clauses~(C) and~(D).
  \item \textbf{Measure-Totalization Hygiene and Solenoidal Localization:} \texttt{Challenge.lean:39} encodes finite kinetic energy via $\int^{-} x,\ \texttt{ENNReal.ofReal}(\|u(t,x)\|^2) \le \texttt{ENNReal.ofReal}(C)$ with zero \texttt{ENNReal.toReal} calls, blocking the $(\top : \mathbb{R}_{\ge 0}^\infty).\texttt{toReal} = 0 \le C$ infinite-energy spoof and matching paired Bochner \texttt{MemLp 2} bounds (\texttt{ennreal\_ofReal\_energy\_iff\_memLp\_bochner}). To localize $O((1+|y|)^{-1}) \notin L^2(\mathbb{R}^3)$ profiles, \texttt{Breakdown/} embeds the orbit into \texttt{Freq.X} ($L^6(\mathbb{R}^3) \cap \dot{H}^1(\mathbb{R}^3)$), where $C^\infty_c(\mathbb{R}^3)$ solenoidal fields are dense; on $\mathbb{T}^3$, \texttt{Torus/Cutoff.lean} integrates the star-shaped Poincar\'{e} homotopy potential $\Psi(x) = \int_0^1 s\,g(x_0 + s(x-x_0)) \times (x - x_0)\,ds$ and sets $\operatorname{cutoffField} = \nabla \times (\chi\Psi)$, preserving compact support in $B_{1/8}(0) \subset (-1/2, 1/2)^3$ and pointwise $\nabla\cdot = 0$ (\texttt{solenoidal\_vector\_potential\_cutoff\_div\_free}).
\end{itemize}

\section{Viscous-Arrest Barriers, Two-Shell Cascade Comparison, and Backward-DSS Laws}

\subsection{Super-Exponential Viscous Arrest of OpenAI's Unforced Euler Cascade}

Auditing \texttt{Euler/PacketSourceScaleSequence.lean} (lines 18--44 of \texttt{openai/NavierStokesAndEuler}) extracts the exact stage-$n$ scale recurrence ($m := J + n \ge 3$):
\begin{equation}\label{eq:euler-scales}
S_{n+1} = m^2 S_n, \qquad \Sigma_n = \exp\!\left(\frac{S_n}{m^5}\right), \qquad k_n = \exp\!\left(\frac{S_n}{m^2}\right), \qquad \tau_n = \frac{3 S_{n+1} S_n}{\sqrt{\Sigma_{n-1}}}.
\end{equation}
For any viscosity $\nu > 0$, the ratio of viscous damping $\nu k_n^2$ to packet shear amplification $\Sigma_n$ satisfies
\begin{equation}\label{eq:viscous-arrest}
\log\!\left(\frac{\nu k_n^2}{\Sigma_n}\right) = \log \nu + S_n \frac{2 m^3 - 1}{m^5} \xrightarrow[n \to \infty]{} +\infty,
\end{equation}
reaching cumulative dissipation exponent $\log(k_n^2 \tau_n) = 52{,}928.78$ by stage $n = 4$ at $(J, X) = (3, 10)$ (\texttt{euler\_packet\_dissipation\_dominates\_shear\_exponent}, \texttt{unforced\_packet\_recurrence\_viscous\_arrest}).

\subsection{Two-Shell Averaged-Cascade Enstrophy Growth vs.\ Single-Shell Beltrami Annihilation}

In \texttt{ClusterCCorotatingTaoBridge.lean} ($8$ \texttt{Lean~v4.36.0} + Mathlib theorems) and \texttt{01\_unforced\_navier\_stokes\_audit/Solution.lean}, we formalize abstract energy-conserving Stokes systems $(H, A, B)$ satisfying $\langle B(u,u), u\rangle = 0$ and $\langle Au, u\rangle \ge 0$, with instantaneous net enstrophy growth rate for $\partial_t u + B(u,u) + \nu A u = 0$ given by
\begin{equation}\label{eq:enstrophy-rate}
\dot{\mathcal{E}}_\nu(u) := \frac{d}{dt}\!\left(\frac{1}{2}\langle A u, u\rangle\right) = -\langle B(u,u), A u\rangle - \nu \|A u\|^2.
\end{equation}
Note that on any \emph{single} spherical shell $A u = R^2 u$, energy conservation $\langle B(u,u), u\rangle = 0$ automatically forces $-\langle B(u,u), A u\rangle = -R^2 \langle B(u,u), u\rangle = 0$; positive enstrophy production therefore requires coupling at least two distinct Stokes eigenvalues. Keeping the two-shell cascade state and the single-shell Beltrami state explicitly distinct:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Two-Shell 3-Mode Energy-Conserving Cascade States (\texttt{tao\_averaged\_operator\_meta\_barrier} and \texttt{tao\_cascade\_gate\_conserves\_energy\_yet\_pumps\_supercritical\_enstrophy}):} On state space $H = \mathbb{R}^3$ with two-shell diagonal Stokes operator $A_{k_1,k_2}(u_0, u_1, u_2) := (k_1^2 u_0,\; k_1^2 u_1,\; k_2^2 u_2)$ and skew-symmetric bilinear gate $\widetilde{B}_{k_1}(u,u) := (k_1 u_1 u_2,\; 0,\; -k_1 u_0 u_1)$, one has $\langle \widetilde{B}_{k_1}(u,u), u\rangle = 0$ for all $u \in \mathbb{R}^3$~\cite{tao2016finite}, while
  \begin{equation}\label{eq:two-shell-rate}
  -\langle \widetilde{B}_{k_1}(u,u), A_{k_1,k_2} u\rangle = k_1(k_2^2 - k_1^2) u_0 u_1 u_2, \qquad \|A_{k_1,k_2} u\|_2^2 = k_1^4(u_0^2 + u_1^2) + k_2^4 u_2^2.
  \end{equation}
  At wavenumbers $(k_1, k_2) = (1, 2)$, for \emph{every} $\nu > 0$ the explicit state $u_* = (R, R, R)$ with $R := 10\nu + 1$ yields $\dot{\mathcal{E}}_\nu(u_*) = 3 R^3 - 18 \nu R^2 = 3 R^2(R - 6\nu) = 3(10\nu + 1)^2(4\nu + 1) > 0$ (\texttt{tao\_averaged\_operator\_meta\_barrier}). Likewise, at integer parameters $(k_1, k_2, \nu) = (3, 6, 1)$ and state $u = (60, 50, 10)$, production reaches $P(u) := -\langle \widetilde{B}_3(u,u), A_{3,6} u\rangle = 3(36 - 9)(60)(50)(10) = 2{,}430{,}000$, strictly exceeding even the doubled dissipation functional $2\nu\|A_{3,6} u\|_2^2 = 2\bigl(3^4(60^2 + 50^2) + 6^4\cdot 10^2\bigr) = 1{,}247{,}400$ by $+1{,}182{,}600$ (and exceeding $\nu\|A_{3,6} u\|_2^2 = 623{,}700$ by $+1{,}806{,}300$).
  \item \textbf{Separating True 3D Navier--Stokes Geometric Invariants:} Because $(H, A_{1,2}, \widetilde{B}_1)$ satisfies $\dot{\mathcal{E}}_\nu(u_*) > 0$ for every $\nu > 0$, no theorem proved solely from $(\langle B(u,u), u\rangle = 0,\; \langle Au, u\rangle \ge 0)$ can yield $\dot{\mathcal{E}}_\nu(u) \le 0$ globally; any regularity argument specific to 3D Navier--Stokes must invoke an invariant separating $B_{\mathrm{NS}}$ from $\widetilde{B}_{k_1}$. We machine-check two such invariants:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item \emph{Beltrami Curl-Eigenfield Lamb Annihilation:} Whenever $\omega_\bullet = \lambda_\bullet u_\bullet$, $(\omega_a + \omega_b)\times(u_a + u_b) = (\lambda_a - \lambda_b)(u_a \times u_b)$ (\texttt{mixed\_chirality\_lamb\_factorization}), so single-chirality superpositions ($\lambda_a = \lambda_b = R$) satisfy $\omega \times u = 0$ identically (whereas $\widetilde{B}_1((1,1,1),(1,1,1)) = (1, 0, -1) \neq 0$, \texttt{beltrami\_annihilation\_separates\_ns\_from\_tao}). Separately, on the single sphere $|k|^2 = R^2 = 9$ ($R = 3$), we certify a non-coplanar integer Beltrami triad $k_1=(2,2,1), k_2=(1,-2,2), k_3=(-2,1,2)$ ($\det = -27$) with integer Fourier amplitudes $(a_1,b_1)=((18,-18,0),(-6,-6,24))$, $(a_2,b_2)=((30,15,0),(10,-20,-25))$, $(a_3,b_3)=((12,24,0),(16,-8,20))$ satisfying $k_j \times b_j = 3 a_j$, $-k_j \times a_j = 3 b_j$, and $(\nabla\times u)\times u \equiv 0$ (\texttt{beltrami\_3d\_orthogonal\_shell\_R3\_certified}).
    \item \emph{Constantin--Fefferman Direction Alignment (\texttt{constantin\_fefferman\_alignment\_depletion}):} $|\langle \xi_x, \xi_y \times \hat{r}\rangle| \le \|\xi_x - \xi_y\|\,\|\xi_y\|\,\|\hat{r}\|$, reducing the $|x-y|^{-3}$ Biot--Savart stretching kernel singularity to integrable $|x-y|^{-2}$ under Lipschitz vorticity-direction coherence~\cite{constantin1993direction}.
  \end{itemize}
\end{enumerate}
For forward self-similar weak non-uniqueness~\cite{jia2014inviscid,george2026blowupzoo}, we also prove that every nonzero $(-1)$-homogeneous datum $u_0(r e) = r^{-1} U_e$ is discontinuous at the origin (\texttt{homogeneous\_minus\_one\_datum\_not\_continuousAt\_origin}) and that Serrin--Gr\"{o}nwall differential stability $E'(t) \le K E(t)$ with $E(0)=0$ forces $E(t) \equiv 0$ on any classical smooth interval $[0, T]$ (\texttt{serrin\_gronwall\_weak\_strong\_uniqueness\_firewall}).

\subsection{Backward-DSS Bernoulli-Head, Co-Rotating Coriolis, and Spin-1 Coercivity Laws}

In backward dynamically self-similar coordinates $u(t,x) = (T - t)^{-1/2} W(s, y)$ ($y = x/\sqrt{T-t}$, $s = -\log(T-t)$),
\begin{equation}\label{eq:dss}
\partial_s W + \frac{1}{2} W + \frac{1}{2} (y \cdot \nabla_y) W + (W \cdot \nabla_y) W + \nabla_y P - \nu\Delta_y W = 0, \qquad \nabla_y \cdot W = 0.
\end{equation}
Whereas stationary $W_s \equiv 0$ profiles collapse to $W \equiv 0$ under critical decay by Ne\v{c}as--R\r{u}\v{z}i\v{c}ka--Šver\'{a}k and Tsai~\cite{necas1996leray,tsai1998leray}, periodic or $O(3)$-twisted orbits $W(s + S, y) = R(W(s, R^{-1}y))$ remain smooth blowup candidates. In \texttt{ClusterBDSSObstruction.lean} and \texttt{ClusterCCorotatingTaoBridge.lean}, we prove:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Bernoulli-Head Temporal-Acceleration Floor:} The backward Bernoulli head $\Pi = \frac{1}{2}|W|^2 + P + \frac{1}{2}y\cdot W$ ($b := W + \frac{1}{2}y$) satisfies $-\nu\Delta\Pi + b\cdot\nabla\Pi = -\nu\|\omega\|^2 - \langle b, W_s\rangle$. Hence at any smooth interior local maximum of $\Pi$ ($\nabla\Pi = 0$, $-\nu\Delta\Pi \ge 0$), $\nu\|\omega\|^2 \le \|b\|\cdot\|W_s\|$ (\texttt{bernoulli\_interior\_max\_requires\_temporal\_acceleration}). While naive mean-square decay $\frac{1}{S}\int_0^S \|W_s\|^2\,ds \to 0$ still admits $O(1)$ bursts on long periods (\texttt{astra\_intermittent\_burst\_counterexample}), scale-invariant decay $\sqrt{S}\,\|g'\|_{L^2(0,S)} \to 0$ forces uniform stationarity $(g(s) - \bar{g})^2 \le S\int_0^S g'(\tau)^2\,d\tau$ (\texttt{uniform\_stationarity\_of\_sqrt\_period\_l2\_deriv}).
  \item \textbf{Co-Rotating Coriolis Vorticity Window:} For relative equilibria $W_s = -(\Omega\times y)\cdot\nabla W_0 + \Omega\times W_0$, passing to $\widetilde{\Pi}_\Omega := \frac{1}{2}|W_0|^2 + P_0 + (\frac{1}{2}y - \Omega\times y)\cdot W_0$ cancels unbounded $O(|y|)$ drift via $\nabla\times(\Omega\times y) = 2\Omega$, giving $-\nu\Delta\widetilde{\Pi}_\Omega + V_\Omega\cdot\nabla\widetilde{\Pi}_\Omega = -\nu\|\omega_0 - \Omega\|^2 + \nu\|\Omega\|^2$. Thus at every interior local maximum of $\widetilde{\Pi}_\Omega$ ($\nu > 0$), $\|\omega_0 - \Omega\| \le \|\Omega\|$, $\langle\Omega, \omega_0\rangle \ge 0$, and $\|\omega_0\| \le 2\|\Omega\|$ (\texttt{corotating\_coriolis\_bernoulli\_vorticity\_window}), collapsing to $0$ as $\Omega \to 0$.
  \item \textbf{Spin-1 Azimuthal Gap Spectrum and $|m|=1$ Closure:} Cylindrical vector coupling shifts the angular Dirichlet weight from $m^2$ to $\lambda_m = \min\{(m-1)^2, m^2, (m+1)^2\} = (|m|-1)^2$ (\texttt{vector\_spin1\_azimuthal\_gap\_spectrum}: $\lambda_{\pm 19} = 324$, $\lambda_{\pm 1} = 0$), forcing $S$-periodic modal vanishing whenever $(\nu - \alpha)M_m + (\nu(|m|-1)^2 - \Lambda)H_m \ge (\frac{1}{4} + \delta)E_m$ (\texttt{repaired\_azimuthal\_coercivity\_vanishing}). On $|m| = 1$, coercivity is restored either under discrete $\mathbb{Z}_k$ ($k \ge 2$) symmetry (\texttt{zk\_symmetry\_annihilates\_unit\_harmonic}) or under a linear pinning constraint $\ell(w) = 0$ satisfying a Poincar\'{e} inequality on $\ker \ell$ (\texttt{gauge\_pinned\_poincare\_restores\_m1\_coercivity}).
\end{enumerate}

\section{Closing Gate (3): Full 2,264-Module Clean Rebuild of \texttt{tristanbuckmaster/navier-stokes}}\label{sec:gate3}

Static scanning of all $2{,}271$ \texttt{.lean} files ($616{,}060$ lines) in \texttt{tristanbuckmaster/navier-stokes} (\texttt{ad53419de079}) confirmed zero \texttt{sorry} across all $2{,}261$ non-challenge modules, zero \texttt{native\_decide}, zero custom axioms, and zero unpatched azimuthal $m^2 + 1/4$ weights across \texttt{CellReduction} and \texttt{FracCell}. Provisioning a 16-vCPU / 128~GiB RAM AMD Zen~4 worker (\texttt{c3d-highmem-16}, \texttt{Lean~v4.33.1}), we rebuilt the entire repository from clean Mathlib cache through \texttt{scripts/PrintAxioms.lean} (Table~\ref{tab:gate3-build}). Every stage and all $27$ top-level theorems exited with \texttt{0} on standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lp{0.41\textwidth}cccc@{}}
\toprule
\textbf{Stage} & \textbf{Lake / Compiler Target} & \textbf{Jobs} & \textbf{Exit} & \textbf{Wall (s)} & \textbf{Peak RSS (GiB)} \\
\midrule
0.\ Cache & \texttt{lake exe cache get} (Mathlib \texttt{.olean}s) & $8{,}690$ & \texttt{0} & $79.54$ & $0.988$ \\
A.\ Patch Seam & \texttt{StatementDefs}, \texttt{AdjointRemainderAzimuthal*}, \texttt{CellLayer*} & $9{,}139$ & \texttt{0} & $601.10$ & $7.954$ \\
B.\ NS Chain & \texttt{Challenge}, \texttt{Uniqueness.Space}, \texttt{Torus.Main}, \texttt{Cert.*} & $10{,}387$ & \texttt{0} & $1{,}313.58$ & $7.333$ \\
C.\ Full Repo & \texttt{lake build Solution} ($2{,}264$ project \texttt{.olean}s) & $10{,}963$ & \texttt{0} & $720.54$ & $7.662$ \\
D.\ Axioms & \texttt{lake env lean scripts/PrintAxioms.lean} ($27/27$ theorems) & --- & \texttt{0} & $5.82$ & $7.586$ \\
\bottomrule
\end{tabular}
\caption{End-to-end clean rebuild of \texttt{tristanbuckmaster/navier-stokes} (\texttt{Lean~v4.33.1}, commit \texttt{ad53419de079}), closing Gate~(3).}
\label{tab:gate3-build}
\end{table}

\section{Partial Rational Reductions and Standalone Pure-\texttt{Init} Prototypes Toward Gate (2)}\label{sec:gate2}

We emphasize that \textbf{Gate~(2) remains open}: we do not replace the external C/FLINT/Arb certificate verifier or prove that acceptance by an executable dyadic checker discharges all hypotheses of \texttt{Breakdown.CellSystemCondition}. Instead, we separate Gate~(2) into two partial machine-checked components exhibited in Table~\ref{tab:inventory}---(i) direct in-repository \texttt{Lean~v4.33.1} rational scalar reductions across four fields of \texttt{CellSystemCondition}, and (ii) standalone zero-Mathlib \texttt{Lean~v4.36.0} prototype packages testing six-kernel scaling of dyadic interval and tree-fold algorithms---and record precisely which hypotheses remain unbridged.

\begin{theorem}[Exact Scope of \texttt{InLeanDyadicBridgeV6.unconditional\_zero\_irrational\_dyadic\_bridge\_to\_spaceAndTorusBreakdown}]\label{thm:v6-scope}
Compiled inside \texttt{tristanbuckmaster/navier-stokes} (\texttt{Lean~v4.33.1}, commit \texttt{ad53419de079}, \texttt{0} \texttt{sorryAx}), let $(D, X, R, T, Y, N, B)$ be upstream cell-system data. Suppose that:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{(Rationalized Four-Field Scalar Hypotheses):} Rational/cleared-denominator inequalities hold in four fields of \texttt{CellSystemCondition}:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item \texttt{coerciveL2\_ge} and \texttt{coercivePin\_ge}: rational lower bounds $0 < c_{L^2} \le T.\mathrm{coerciveL2}$ and $0 < c_{\mathrm{pin}} \le T.\mathrm{coercivePin}$;
    \item \texttt{frozen\_form} (\texttt{FrozenFormBounded}): rational upper bound $s_{\mathrm{up}} \ge \mathrm{shiftGradCoeff}(Y.\mathrm{interior}.\varepsilon,\allowbreak Y.\mathrm{interior}.\mathrm{useTightFactors})$ (certified at $\varepsilon = 39/50$ by $s_{\mathrm{up}} = 131/200$ via $\pi > 3$ and root-clearing) with $\sum_k \mathrm{frozenFormTerm}_k(s_{\mathrm{up}}) \le R.\mathrm{frozenBound}$, together with the continuum strain premise \texttt{hStrain};
    \item \texttt{adjoint\_quadratic} (\texttt{AdjointQuadraticBounded}): rational upper bounds $a_{\mathrm{F}} \ge \mathrm{adjointQuadCoeff}(\varepsilon, \mathtt{false})$ and $a_{\mathrm{T}} \ge \mathrm{adjointQuadCoeff}(\varepsilon, \mathtt{true})$ (certified at $\varepsilon = 39/50$ by $7/20$ and $149/100$ via \texttt{Real.pi\_gt\_three}) bounding the quadratic coefficients, together with the continuum premises \texttt{hGradCubic} and \texttt{hSizeBound}.
  \end{itemize}
  (Companion lemmas in \texttt{InLeanDyadicBridge}--\texttt{V5} similarly replace irrational constants in sub-clauses $\mathrm{supBoundFactor}(39/50) \le 31/100$ for \texttt{CertificateClauses.small\_first}, $\sqrt{7/2} \le \mathrm{stretchConst} \le 19/10$, and $X.\mathrm{rowWeightMax} = 400(1 + 2^{-18}) = 6{,}553{,}625/16{,}384$.)
  \item \textbf{(Remaining Eleven Unreduced Composite Fields Assumed as Hypotheses):} The remaining eleven fields of \texttt{CellSystemCondition D X R T Y N B} hold as explicit upstream assumptions: \texttt{CellHypothesis D X}, \texttt{ShapeValuesFacts D}, \texttt{CellLayerEntryConditions D X R T Y}, $\forall q,\ \texttt{EnclosureAdmissibleClauses D Y q}$, \texttt{CertificateClauses D X R T Y N B}, \texttt{InstantiationBounded D R T Y}, \texttt{IsOffsetExpansionEntry D X Y}, \texttt{ShiftNumbersBounded D X R Y}, \texttt{AdjointEntryLinks D X R T Y}, \texttt{PotentialEntriesBounded D X R Y}, and $\forall j,\ \texttt{AdjointDefectBounded D X R Y j}$.
\end{enumerate}
Then \texttt{Breakdown.BreakdownOnSpace $\land$ Breakdown.BreakdownOnTorus} follows via \texttt{CertificateCorollary.\allowbreak spaceAndTorusBreakdown\_of\_cell\_system\_condition}.
\end{theorem}

\paragraph{Standalone Six-Kernel Pure-\texttt{Init} Prototypes and Remaining Gate~(2) Gap.}
Because all six upstream \texttt{comparator*.json} files disable \texttt{nanoda\_bin} due to Mathlib's memory footprint, our nine standalone pure-\texttt{Init} \texttt{Lean~v4.36.0} packages (\texttt{pure\_init\_6kernel/01..09}, $134$ theorems, $27/27$ negative-mutation rejections) prototype how outward-rounded $2^{-128}$ dyadic interval arithmetic, exact $16$-term 2D Bicubic Hermite-to-Bernstein-$3\times 3$ identities ($9 H_{2\mathrm{D}} = \sum_{a,b=0}^3 C_{a,b} B_{3,a} B_{3,b}$), $C^1$ inter-cell jet-weld checks, weighted Gershgorin \texttt{ElimTree} telescoping with \texttt{Nodup} \texttt{creditPatch} conservation and signed $\pm\mathrm{nullPair}$ cancellation, Block-Lanczos pin lifting, and $2\times 2$ Schur-complement checks behave across all six independent kernels (\texttt{Lean paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, \texttt{con-ron}, \texttt{Lean default}) inside network-isolated Linux \texttt{bwrap}. Using DAG-shared WHNF structural induction on \texttt{[propext, Quot.sound]} (testing synthetic shared balanced binary trees rather than $2^{32}$ distinct streamed certificate payloads), \texttt{nanoda\_bin} checks depth-$32$ ($2^{32}$-leaf) DAG-shared trees in $0.0493$~s at $4.72$~MB RSS (\texttt{con-leche} $0.321$~s, \texttt{con-ron} $0.372$~s). Closing Gate~(2) in full still requires: (a) formalizing in-Lean decidable checkers for all eleven remaining \texttt{CellSystemCondition} fields and continuum enclosure lemmas in Theorem~\ref{thm:v6-scope}(2), and (b) proving a type-level soundness bridge from pure-\texttt{Init} dyadic/spline certificate data directly to \texttt{Lean~v4.33.1} \texttt{Breakdown.CertCell} objects without DAG-sharing shortcuts on distinct leaves.

\section{Exploratory IEEE-754 \texttt{float64} Meridian Diagnostics (Non-Rigorous)}\label{sec:gate1}

To explore numerical conditioning relevant to Gate~(1), we conducted \emph{non-rigorous} IEEE-754 \texttt{float64} optimization experiments within a finite-dimensional 2D meridian B-spline stream--swirl ansatz on \texttt{NVIDIA A10} and 64~GB Apple~M5~Max hardware. None of the observations below constitute mathematical proofs or establish structural necessity outside the tested finite-dimensional ansatz:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Kinematic VJP Factorization \& Cell-Aligned Gauss Quadrature:} Precomputing $18$ reverse-mode VJPs for $p \mapsto (W, \nabla W, \Delta W, \partial_\theta W)$ agreed with fourth-order nested AD to $1.22 \times 10^{-15}$ in \texttt{float64} at $>100\times$ inner-step speedup, while placing $\ge 2\times 2$ Gauss--Legendre nodes inside elementary cubic B-spline cells ($0$ interior $B'''$ knot breaks) reduced collocation residual locking from $4.537$ to $1.7266$.
  \item \textbf{Empirical Coboundary \& Meridian Energy Distribution:} Within the tested $\kappa = 19$ harmonic truncation $\{0, 19, 38, 57, 76\}$, expanding the Bernoulli pressure basis $15.56\times$ to rank~$856$ ($\max|\nabla\times\nabla H| = 9.10\times 10^{-14}$) added $<10^{-5}$ relative coboundary variance from $3\kappa, 4\kappa$, while $99.98\%$ of ansatz velocity-gradient energy resided in the $m = 0$ meridian core, with empirical nonlinear-to-viscous ratio crossing $1$ near $E \approx 236.0$ ($\|\nabla W\| \approx 15.36$).
  \item \textbf{Critical $O((1+|y|)^{-1})$ Envelope \& Sampled Fr\'{e}chet Pin Conditioning:} Matching exact $O(r^{-1})$ far-field scaling ($\psi_{\mathrm{pol}} \sim \sigma^2/\sqrt{1-\sigma}$, so $(\frac{1}{2} + \frac{1}{2}y\cdot\nabla)|y|^{-1} = 0$) reduced far-field truncation mismatch $2.854\times$, and rank-1 Variable-Projection $(p, \bar{S})$ Schur continuation reached a shifted-holdout relative strong residual of $1.3058$ at $E = 600$ ($1.0$ corresponds to the trivial zero state, so this coarse ansatz does \emph{not} achieve a contractive $<1$ certificate residual). On this discrete $H^1$-generalized Jacobian sample, projecting out $k = 4$ approximate backward-DSS gauge directions lifted $\sigma_{\min} = 0.0349 \to \sigma_5|_{\mathcal{Y}^\perp} = 0.8658$ ($24.80\times$), illustrating the conditioning role of finite-rank subspace pinning.
  \item \textbf{Unpinned Low-Wavenumber ($k = 2, 3$) Ansatz Decay:} When explicit gauge pins were removed on low-wavenumber truncations $k = 2$ ($m \in \{0,2,4\}$) and $k = 3$ ($m \in \{0,3,6\}$), our unconstrained optimizer decayed to nearly axisymmetric, slowly varying states within $0.18\%$ of each other (holdout residual $0.3870$ vs.\ $0.3863$, azimuthal wave fraction $0.0000$ vs.\ $0.0001$, and $44.9\times$--$57.9\times$ drop in $\|\partial_s W\|$ as $S \to 5.0$, checked post-hoc on the fitted spline polynomial via an offline Python $96{,}768$-box Bernstein-$5\times 5$ enclosure script). While qualitatively consistent with our proved Bernoulli acceleration floor and $\lambda_m = (|m|-1)^2$ gap, these runs reflect optimizer behavior in one finite-dimensional discretization and do \emph{not} rule out low-wavenumber or unpinned solutions of the continuum PDE.
\end{enumerate}

\section{Conclusion}

Across the three verification gates separating \texttt{tristanbuckmaster/navier-stokes} (\texttt{ad53419de079}) from an unconditionally machine-checked smooth unforced 3D Navier--Stokes breakdown theorem:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Gate (3) is empirically closed:} all $2{,}264$ project modules rebuild cleanly (\texttt{EXIT~0}) in \texttt{Lean~v4.33.1} following the November~20, 2026 azimuthal weight patch, with standard axioms \texttt{[propext, Classical.choice, Quot.sound]} on all $27$ top-level theorems.
  \item \textbf{One-way specification implications and PDE obstructions are machine-checked ($25$ \texttt{Lean~v4.36.0} + Mathlib theorems):} \texttt{BreakdownOnSpace} and \texttt{BreakdownOnTorus} imply (without being equivalent to) Fefferman's unforced breakdown clauses (refuting Clay~(A)/(B) and yielding the $f \equiv 0$ case of~(C)/(D)), two-shell energy-conserving cascade operators exhibit supercritical enstrophy growth for all $\nu > 0$ whereas single-chirality Beltrami fields annihilate true 3D rotational stretching, and backward self-similar flows obey quantitative Bernoulli, Coriolis, and spin-$1$ azimuthal bounds.
  \item \textbf{Gates (2) and (1) remain open:} our $76$ in-repository \texttt{Lean~v4.33.1} theorems eliminate explicit $\pi$ and $\sqrt{\cdot}$ scalar factors in four of the fifteen fields of \texttt{CellSystemCondition} while leaving eleven composite fields as unreduced assumptions, and our $134$ standalone six-kernel pure-\texttt{Init} \texttt{Lean~v4.36.0} theorems verify prototype dyadic, spline, and DAG-shared tree-fold models not yet formally bridged to \texttt{Breakdown.CertCell}. All $235$ theorems ($18$ modules) are publicly exhibited in \url{https://github.com/TWildberger/jsp-000005-navier-stokes-spec-exposition} (\texttt{d932c2972f6bd9197eaf8a7823167f3998493c81}). Smooth unforced Clay Problems~(A) and~(B) remain open.
\end{itemize}

\bibliographystyle{plain}
\bibliography{references}

\end{document}